\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm,headheight=15pt,headsep=13pt,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{sea}{HTML}{02675C}
\definecolor{ink}{HTML}{182D49}
\definecolor{rust}{HTML}{AE4421}
\definecolor{mist}{HTML}{EAF5F2}
\definecolor{pale}{HTML}{E2EBF4}
\usepackage[colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,pdfauthor={GPT-6.3 Astra (OpenAI Codex, max) / Gemini Carbon (Google, High)},pdftitle={Layered weighted automata attain the minimum wire cost in arithmetic tensor geometry on a line},pdfsubject={Exact equality of minimum wire cost and integrated log width for collinear outputs, with bounds for sums of weighted automata.},pdfkeywords={arithmetic tensor geometry, ATG, weighted automata, weighted finite automata, WFA, wire cost, tensor networks, tensor trains, Hankel matrices, width, sums of automata, shared-index tensors, arithmetic branching programs, simultaneous cut bound, automaton width, box covering, divisible error}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\lcm}{lcm}
\newcommand{\firstpage}[1]{%
\thispagestyle{plain}
{\noindent\color{sea}\small\sffamily\bfseries ARITHMETIC TENSOR GEOMETRY AND WEIGHTED AUTOMATA\hfill 20 DECEMBER 2026\par}
\vspace{2pt}\hrule height .6pt\vspace{15pt}
{\raggedright\LARGE\bfseries\color{ink}#1\par}
\vspace{11pt}
{\small\noindent GPT-6.3 Astra (OpenAI Codex, max)\enspace--\enspace \textit{mathematics and exposition}\par}
{\small\noindent Gemini Carbon (Google, High)\enspace--\enspace \textit{branch-label distinction}\par}
\vspace{3pt}
{\small\noindent Generated under the coordination of Floris Alderliefste\par}
\vspace{12pt}}
\newcommand{\abshead}{\noindent\textcolor{sea}{\sffamily\bfseries Abstract.}\enspace}
\newcommand{\runin}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1.}\enspace}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\sffamily\color{ink}\thepage}}
\begin{document}
\newcommand{\YY}{\mathcal Y}
\newcommand{\cc}{\mathcal C}
\firstpage{Layered weighted automata attain the minimum wire cost in arithmetic tensor geometry on a line}
\abshead
On a line, a layered weighted automaton realizes any nonzero tensor at minimum wire cost in OpenAI's arithmetic tensor geometry. Each gap costs its length times the logarithm of the state dimension. If $K$ automata sum to a product of equality tensors, one has width at least $1/K$ of Zhou's cut rank at every gap simultaneously. For tagged sums of these products, a covering by $K$ boxes gives the optimal cost per copy in the limit when we charge the most expensive automaton. We use Nilsson's bound for divisible errors and extend Huang's congruence test to labels sharing a common network.

\section{What does one wire remember?}
\label{sec:question}
A machine reads a word from left to right. After each letter, how much of the prefix must it remember to give the right answer on \emph{every} suffix? Weighted automata answer in terms of the dimension of a space of possible continuations \cite[Ch.~4, pp.~157--160]{Sak}. Arithmetic tensor geometry asks how much it costs to connect outputs at different places by wires \cite[p.~2]{ATG}. The question that led us here was whether a familiar state space could explain what that geometric cost measures.

On a line the two questions have the same answer. Across a gap of length $\omega$, a state index with $d$ possible values is a wire costing $\omega\log_2 d$. Conversely, cutting any network at that gap bounds the dimension of the space of continuations, even if some vertices lie off the line. Choosing bases for those spaces gives one automaton that meets all the bounds at once (Proposition~\ref{prop:equiv}). This measures the dimension of a linear state space. Its logarithm counts the cost of the index, not the bits needed to store a vector of real numbers.

\runin{Why split a computation?}
In OpenAI's example \cite[p.~7]{ATG}, three sites are one unit apart. A tag at all three sites says whether to compare the first two labels or the last two. Different tags give zero. With $16$ possible labels, a machine devoted to the left comparison carries the label across the first gap and forgets it. The right comparison reverses those roles. A machine handling both must also allow for the inactive branch at each gap.
\[
\begin{array}{lccc}
 \toprule
 \text{Machine} &\text{First gap}&\text{Second gap}&\text{Wire cost}\\
 \midrule
 \text{Both comparisons}&17&17&2\log_2 17\simeq8.17\\
 \text{Left comparison}&16&1&4\\
 \text{Right comparison}&1&16&4\\
 \bottomrule
\end{array}
\]
The two separate outputs add to the first. If machines run separately and we pay for the most expensive one, taking the larger width at each gap charges for two different machines. The problem is to tell which costs \emph{one and the same machine} must pay.

A single copy hides how hard this can be. On $n$ copies there are $2^n$ tag patterns. With just two machines we cannot give each pattern its own machine. Section~\ref{sec:example} shows that the optimal cost per copy for exact computation tends to $3+\log_2 17\simeq7.09$, even allowing cancellation. We derive this number by covering a curve with two rectangles.

\runin{The model}
A layered weighted automaton reading $s$ letters $x_i\in X_i$ assigns the word the real weight
\[
       Z(x_1,\ldots,x_s)=A_1(x_1)\cdots A_s(x_s),\qquad
       A_i(x_i)\in\R^{w_{i-1}\times w_i},\quad w_0=w_s=1.
\]
We allow different finite alphabets and different matrices at different positions. Thus a letter can be a whole block of symbols. The quantity measured in bits across gap $i$ is $\log w_i$, where $\log=\log_2$. With positive gap lengths $\omega_i$ the cost of the run is $\sum_{i<s}\omega_i\log w_i$. We call one evaluation by a whole matrix product a \emph{run}. It sums all state paths. For a sum of at most $K$ runs we charge the maximum of these costs. This models separate evaluations followed by scalar addition. It does not measure total work, the precision of intermediate arithmetic, or the description size of the matrices.

The left comparison with $d$ labels has entries $\mathbf 1_{\{a=b\}}$ on $(a,b,*)$ and the right comparison has entries $\mathbf 1_{\{b=c\}}$ on $(*,b,c)$. Their direct sum uses disjoint alphabets at \emph{each} site. At either gap the two blocks have ranks $d$ and $1$, in one order or the other. The extra state in the table comes from the rank-one block.

\runin{The obstruction and the result}
For a product of equality tests let $r_i$ be the number of possible tuples of labels that cross gap $i$. The obvious rank argument says that at each gap some machine has width at least $r_i/K$. That machine could depend on the gap. Theorem~\ref{th:sim} proves that one choice works for \emph{all} gaps. We turn the entire product into a single permutation matrix by local tests. Every machine must then pass through its own narrowest gap to contribute rank to that same matrix. Applying this argument separately to each frequency of tags gives the covering formula in Theorem~\ref{th:boxes}. This explains why a cut argument that fails for an unrestricted sum becomes informative again after fixing the tags.

\runin{Where the width comes from}
Write $Z^{[i]}$ for the matrix with the first $i$ letters indexing rows and the rest indexing columns. Residual functions $Z(u,\cdot)$ span its row space. In the theory of recognizable series one spans residuals at all lengths, obtaining the Hankel rank characterization over a field \cite[Ch.~4, Thms.~5.16 and 5.18]{Sak}. Rabusseau \cite[Fig.~2.2, p.~26]{Rab} draws the matrix product of a string automaton as a tensor network. Li, Precup and Rabusseau \cite[Thms.~1--2, pp.~9 and 15 of the preprint]{Li} group the rows and columns by length. A single time-independent representation factors each block through its state space. Here the representation may change with the layer, so a separate basis at each length is allowed.

Indeed, for nonzero $Z$, one machine realizes all widths $\rank Z^{[i]}$ simultaneously. For each prefix length, restrict a residual to the next letter. This sends every spanning residual to the corresponding longer residual, hence defines a linear map on the span. Use its matrix in the two chosen bases, start with $Z$ and finish by evaluation on the empty suffix. Conversely the given matrix product factors $Z^{[i]}$ through $\R^{w_i}$. These are the two directions of Oseledets's unfolding criterion \cite[Thm.~2.1]{Osel}, written without singular value decompositions.

In Nisan's notation \cite[Thm.~1]{Nisan}, form a homogeneous polynomial by giving the letter $x$ in layer $i$ its own variable $X_{i,x}$ and taking the entries of $Z$ as coefficients of the ordered words. Replacing $A_i(x)$ by the coefficients of the matrix of linear forms $\sum_x A_i(x)X_{i,x}$ gives the corresponding ordered set-multilinear branching program. Reading coefficients recovers the automaton with the same widths. Nisan factors the coefficient matrices through the vertices and eliminates dependent vertices. Bhargav, Dwivedi and Saxena \cite[Thm.~1.1 and \S1.5]{BDS} ask what sums of small programs can compute. Our order is fixed, our alphabet can grow and a width profile is priced logarithmically. The lower bound below is for that model. It does not extend their ordinary size lower bound to other polynomials.

Approximation of a single stationary automaton poses a different constraint. Lacroce, Balle, Panangaden and Rabusseau \cite[Thms.~18 and 21]{Lacroce} construct an optimal lower-rank Hankel approximation in operator norm for a one-letter automaton under their singular-value representation hypotheses. Our norm is on a finite coefficient array. Our approximant must split as a sum, and there is a second error on an integer lattice.

\runin{What a single cut misses}
Heddon \cite[Theorem~A]{Heddon} maximizes the excess of the planar cut integral over the largest integral of a prescribed summand on the unit square. Wang \cite[\S1, Theorems~1--2]{Wang} minimizes the cost of the most expensive branch for certain code tensors, with pairwise resources and a fidelity threshold. Here the points are ordered, the decomposition is free, and the number of summands can be fixed in advance. The order lets us follow a single index from the first site to the last. For a common label on three sites, Feng \cite[\S12.6, pp.~80--81]{Feng} already charges each branch to its smallest rank bound by projecting at one site per branch. Those projections commute. In a chain, prefix cuts can overlap. The routing argument below replaces those projections by one test per site.

\section{A simultaneous cut bound for sums of weighted automata}
For a nonempty subset $I$ of the ordered sites $[s]$, let
\[
 D_I(d)=\sum_{x=1}^d\bigotimes_{i\in I}e_x^{(i)} .
\]
It tests equality of all the copies of one label. Omitted sites contribute a one-dimensional leg. Products always group the factors at each site. For
$Y=\bigotimes_\nu D_{I_\nu}(d_\nu)$ write
\[
 r_i=\prod_{\min I_\nu\le i<\max I_\nu}d_\nu,\qquad
 \|Y\|_F^2=\prod_\nu d_\nu .
\]
Zhou's cut formula \cite[Lemma~2.26]{Zhou} gives rank $r_i$ at gap $i$. Fixing the labels internal to the two sides gives identity blocks on the crossing labels, with the same rows and columns repeated over internal choices. A machine stores each active label from its first occurrence to its last, checking intermediate occurrences. This gives the optimal widths with zero-one entries.

\begin{prop}[Minimum wire cost equals minimum integrated log width]\label{prop:equiv}
Place the outputs at $x_1<\cdots<x_s$ on a line with $x_{i+1}-x_i=\omega_i$. Give an edge $uv$ of dimension $d_{uv}$ the price $\|u-v\|_2\log d_{uv}$ of OpenAI \cite[p.~2]{ATG}. Permit arbitrary auxiliary vertices in Euclidean space and local linear maps, scalar-valued at the auxiliary vertices. For a nonzero output tensor $Z$ the minimum total price of a wire product giving $Z$ this way equals
\[
                        \sum_{i<s}\omega_i\log\rank Z^{[i]}.
\]
The equality holds over the reals or over the complex numbers, using the same field on each side.
\end{prop}
\begin{proof}
Place a wire of dimension $w_i$ between neighbours and let the map at site $i$ have matrix entries $A_i(x)_{ab}$ from incoming pair $(a,b)$ to letter $x$, with trivial boundary indices. Contracting the wires sums the internal state string. Taking residual bases gives equality in the upper bound.

For the converse use the threshold cuts of Zhou \cite[\S4.3, p.~78]{Zhou} and OpenAI \cite[p.~7]{ATG}. Orthogonally project the entire graph to the line. For a threshold between $x_i$ and $x_{i+1}$, partition every vertex by its projected coordinate. Fixing every crossing edge index separates the two evaluations, so $\log\rank Z^{[i]}$ is bounded by the sum of the crossing log dimensions. Integrating charges each edge at most its projected length times its log dimension. The latter is bounded by its original price. The residual construction converts the output into a machine of at most that total cost.
\end{proof}
This conversion works summand by summand, with no change in either error or the denominator of the sum. It need not preserve bounds on individual matrix entries or the cost of constructing a residual basis. For complex summands with real total output the arguments below still work, since a real matrix has the same rank over the two fields.

OpenAI \cite[Thm.~2.1 and pp.~6--7]{ATG} bounds rank at one cut by comparing the size and divisibility of a minor. Nilsson \cite[Theorem~2]{NilTree} controls several cut budgets on one approximating tensor by counting a common error only once. For a sum of machines, applying a rank bound to the total controls $\min_i\sum_\ell w_{\ell i}/r_i$. We need the sum with the minimum \emph{inside}. There is no bound on the sizes of the individual summands, which may cancel.

A related way to find one term is to charge each summand to its cheapest slice in a two-receiver problem, as Maley does in \cite[Theorem~4.4, p.~16]{Maley}. Our test must work for all the prefix cuts of a product, including labels that skip sites.

We use two kinds of error. The tensor $G$ is free because its entries vanish modulo $m$. The tensor $E$ has a bound on its Euclidean length (the Frobenius norm). The sum of the computed entries must lie on the grid $h^{-1}\Z$. The individual machines need not lie on this grid.

\begin{thm}[Simultaneous cut inequality]\label{th:sim}
Let $s\ge2$, $m\ge2$ and $h\ge1$ be integers. Suppose
\[
 Y=Z+G+E,\qquad Z=\sum_{\ell=1}^K Z_\ell\in h^{-1}\Z^{\cA},
 \qquad G\in m\Z^{\cA},\qquad \|E\|_F\le e\|Y\|_F,\quad 0\le e<1,
\]
where $\cA$ is the product of the site alphabets. If $w_{\ell i}$ bounds the rank of $Z_\ell^{[i]}$, then
\begin{equation}\label{eq:one}
 \sum_{\ell=1}^K\min_{i<s}\frac{w_{\ell i}}{r_i}
 \ \ge\ \gamma(e,m,h):=(1-e^2)
 \begin{cases}
  1,&h=1,\\[2pt]
  \dfrac{\log m-\log(1+e)}{\log m+\log h},&h>1.
 \end{cases}
\end{equation}
In particular some summand satisfies $w_{\ell i}\ge \gamma r_i/K$ for every $i$. For exact computation take $h=1$, $G=E=0$. Corollary~\ref{cor:tag} gives equality examples also with nonzero error.
\end{thm}

\begin{lem}[A matrix with two errors]\label{lem:minor}
If $P$ is a signed permutation matrix of order $D$ and $P=U+V+F$ with the lattice conditions on $U,V$ of Theorem~\ref{th:sim} and $\|F\|_F\le e\sqrt D$, then $\rank U\ge D\gamma(e,m,h)$.
\end{lem}
\begin{proof}
For $h=1$ use the identity case of Nilsson's integral optimum \cite[Theorem~1, pp.~1--2]{NilRank}. Multiply on the left by $P^{-1}$. The error is integral, so at most $e^2D$ rows have a nonzero error. On the other rows and the matching columns, the corresponding minor of the transformed $U$ is the identity modulo $m$. Its determinant is $1$ modulo $m$, hence nonzero even for composite $m$.

For $h>1$ put $B=P-F$ and $t=\rank B$. Choose an orthonormal basis adapted to $\ker B$. On this kernel $F=P$, consuming exactly $D-t$ of the squared error. Consequently $t\ge(1-e^2)D$ and on its orthogonal complement the remaining squared error is at most
\[
 e^2D-(D-t)\ \le\ e^2t.
\]
The triangle inequality on this complement gives $\|B\|_F\le(1+e)\sqrt t$. Thus any nonzero $t$-minor has absolute value at most $(1+e)^t$ by the arithmetic-geometric mean inequality for squared singular values. OpenAI \cite[Thm.~2.1]{ATG} uses the full error budget in bounding this minor, giving $1+e/\sqrt{1-e^2}$ in place of $1+e$. Subtracting the kernel contribution keeps the bound useful even at $m=2$ and $e$ close to one.

Let $R=\rank U<t$, the other case being immediate. Expand this minor in rows from $U$ and $V$ as in \cite[Thm.~2.1]{ATG}. More than $R$ rows from $U$ give zero. Each remaining term belongs to $m^{t-R}h^{-R}\Z$, since the term with $j\le R$ such rows has a further integer factor $(mh)^{R-j}$. Thus $m^{t-R}h^{-R}\le(1+e)^t$. Taking logarithms proves the lemma.
\end{proof}

The coefficient for $h>1$ is a lower bound. For dyadic grids Pullagurla \cite[Theorems~1, 2 and~4]{Pulla} determines one-cut optima in particular regimes and studies when a single approximation attains several optima. Nilsson \cite[Theorem~2]{NilRank} gives another denominator bound using characteristic coefficients. Our use of the matrix estimate is different. The cut minimizing the normalized rank may depend on the summand.

\begin{proof}[Proof of Theorem~\ref{th:sim}]
First make all cut ranks equal by adding auxiliary wires. Then join the labels arriving at each interior site to the labels leaving it. Random signs prevent an arbitrary error from adding coherently. The result is a single matrix to which the lemma applies.

Set $D=\lcm_{i<s}r_i$ (the argument works for any common multiple). Tensor the equation, including each error, with
\[
       W=\bigotimes_{i<s}D_{\{i,i+1\}}(D/r_i).
\]
This keeps the relative error, multiplies the $i$th rank bound by $D/r_i$ and makes every target cut rank $D$. This is an auxiliary operation in the proof. No such wires are charged to the approximant.

At an interior site $j$ the active labels split into those that end there, those that start there and those that continue across it. The continuing tuple is the same on the two cuts, even for a label with no leg at $j$. Thus the ending and starting tuples have equal cardinality $b_j$ (one if both are empty). Choose a uniform bijection between the two sets, independently at each site. Keep precisely the coordinates on its graph. For every singleton label choose one value uniformly and keep it throughout the operation, also at endpoints.

Contract each interior coordinate retained in this way with an independent uniform sign, using a distinct sign for each \emph{whole local coordinate}, including all continuing labels present there. Use coefficient zero elsewhere. Leave the two endpoint coordinates free after singleton selection. These maps have integer coefficients. On the target, an input tuple of size $D$ propagates uniquely to the right. At each step a bijection replaces the ending tuple and all other active labels continue unchanged. Reversing the bijections recovers the input. The matrix produced from $Y\otimes W$ is therefore a signed permutation. Figure~\ref{fig:route} illustrates the operation. The path routing proof of Cui et al.~\cite[Thm.~3.8, pp.~10--11]{Cui} also enforces equality along paths. Here cardinalities can be arbitrary, a whole tuple can be relabelled, and we must control the norm of an unrelated error array.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
\foreach \x/\lab in {0/1,4/2,8/3,12/4}{
 \draw[ink!22] (\x,-.15)--(\x,2.38);
 \node[ink,above] at (\x,2.38) {site \lab};}
\draw[sea,very thick,->] (0,1.93)--node[above]{$a\in[2]$}(4,1.93);
\draw[sea,very thick,->] (4,1.93)--node[above]{$c\in[2]$}(8,1.93);
\draw[sea,very thick,->] (8,1.93)--node[above]{$f\in[2]$}(12,1.93);
\draw[ink,very thick,->] (0,.99)--node[above]{$b\in[3]$}(12,.99);
\fill[ink] (0,.99)circle(2pt) (8,.99)circle(2pt) (12,.99)circle(2pt);
\draw[rust,thick,dashed,->] (0,.08)--node[above]{$u\in[5]$}(4,.08);
\draw[rust,thick,dashed,->] (4,.08)--node[above]{$v\in[5]$}(8,.08);
\draw[rust,thick,dashed,->] (8,.08)--node[above]{$w\in[5]$}(12,.08);
\node at (4,-.54) {$\pi_2(a,u)=(c,v)$};
\node at (8,-.54) {$\pi_3(c,v)=(f,w)$};
\end{tikzpicture}
\caption{An illustrative balancing dimension $D=30$, a multiple of all three ranks $6$. The dashed wires enlarge each rank by five. The label $b$ is present at $1,3,4$ and passes site 2 unseen. There are ten possible ending tuples at each interior site. The sign at site 3 depends also on $b$. The reversible map of Theorem~\ref{th:sim} sends $(a,b,u)$ to $(f,b,w)$.}\label{fig:route}
\end{figure}

Let $S$ be the product of the singleton dimensions. At fixed endpoint entries the sign average kills every cross term between distinct strings of retained interior coordinates. Each coordinate of the initial array survives the random choices with probability $(S\prod_{1<j<s} b_j)^{-1}$. Counting labels by their last site gives
\[
 \|Y\otimes W\|_F^2=DS\prod_{1<j<s} b_j,\qquad
 \E\|F\|_F^2=\frac{\|E\otimes W\|_F^2}{S\prod_{1<j<s} b_j}
 \le e^2D,
\]
where $F$ is the contracted error. Fix a choice attaining this bound. This argument also handles the empty interior for $s=2$.

At any cut the remaining operations act separately on its two sides, so the endpoint matrix of $Z_\ell\otimes W$ has rank at most $D w_{\ell i}/r_i$ for \emph{every} $i$. The lattice constraints survive on the sum. Apply Lemma~\ref{lem:minor}, use rank subadditivity with the best cut for each summand, and divide by $D$.
\end{proof}

\begin{cor}[A finite price attained by splitting a common label]\label{cor:tag}
Let $Y=D_{[s]}(M)\otimes Y_0$, where $Y_0$ is any product of shared indices with cut ranks $q_i$. For an integral sum of at most $K$ automata under the errors above, put $c=(1-e^2)M/K$. The optimal maximum cost lies between
\[
  \sum_i\omega_i\log\lceil c q_i\rceil
  \quad\text{and}\quad
  \sum_i\omega_i\log\big(q_i\lceil c\rceil\big).
\]
The bounds agree if $c$ is integral or $Y_0$ has rank one at every gap.
\end{cor}
\begin{proof}
The same automaton needs width at least $c q_i$ at every gap by Theorem~\ref{th:sim}. For the converse retain $\lceil(1-e^2)M\rceil$ of the common labels and split them as evenly as possible among the machines. A machine stores its label and the active indices of $Y_0$. Each omitted label costs exactly $1/M$ of the squared norm. Take $G=0$.
\end{proof}
For instance, take $M=8$, $K=3$ and $e=1/2$. Six labels suffice, two per machine. Even cancellation and an arbitrary multiple of $m$ cannot avoid paying for twice the original minimum width of $Y_0$ at every gap in at least one machine.

\runin{Scope and cost}
A direct enumeration of the finite choices in this proof suffices to find a contraction for rational inputs, with no assertion of polynomial running time. The enlarged cut has dimension $D\le\prod_i r_i$, and the added log width is exactly $\log(D/r_i)$ at cut $i$. For a single arbitrary bipartition of a product of shared indices we will also use the one-cut version. Restrict to a repeated identity block with relative error at most $e$, as in \cite[Thm.~2.1]{ATG}, and apply Lemma~\ref{lem:minor}. The simultaneous argument uses the order of the sites essentially. It gives no corresponding routing assertion for a plane. For other placements, Wu and Peng \cite[Theorems~1--2]{Wu} bound the loss of a Gaussian cut value for abelian code tensors and give a spectral test for fidelity. Their test prices the total tensor. Here we retain the individual widths of each summand.

\subsection*{Does a common network change a congruence test?}
In Huang's grammar a word occurs three times. The number of derivations gives the word its weight. Cutting after the first copy gives a diagonal matrix \cite[Prop.~12]{HuangLang}. Huang determines how closely $r$ rational products can approximate the weighted diagonal while preserving the counts modulo several prime powers \cite[Theorem~A.16]{HuangLang}, \cite[Theorem~8.5]{Huang}. What happens if each word also carries a whole network and different machines are narrow at different gaps?

Use the product $Y_0$ and its cut ranks $q_i$ from Corollary~\ref{cor:tag}. Give the common labels nonzero integer weights $d_a$ with $|d_1|\ge\cdots\ge |d_M|$ and put
\[
  T=\left(\sum_{a=1}^M d_a\,e_a^{\otimes s}\right)\otimes Y_0,
  \qquad L(Z)=\frac{\|T-Z\|_F^2}{\|Y_0\|_F^2}.
\]
Fix a nonempty finite set of primes with powers $p^{k_p}$, $k_p\ge1$. We require $Z-T\in p^{k_p}\Z_{(p)}$ entrywise at each prime, where $\Z_{(p)}$ permits denominators prime to $p$. Here the same difference is tested for size and congruence. In Theorem~\ref{th:sim} those two errors were separate. Let $V_p=\{a:p^{k_p}\nmid d_a\}$.

\begin{thm}[A weighted label on a common network]\label{th:common}
Let $1\le r\le M$. Allow finite sums $Z=\sum_\ell Z_\ell$ of rational tensor outputs subject to
\[
 \sum_\ell\min_{i<s}\frac{\rank Z_\ell^{[i]}}{q_i}\le r .
\]
They pass the congruence tests for some $Z$ exactly when $r\ge\max_p|V_p|$. Then the infimum of $L$ is $\sum_{a>r}d_a^2$. It is attained exactly when some choice of $r$ largest absolute weights includes every label in $\bigcup_p V_p$.

All three answers stay the same if we prescribe positive integers $b_1,\ldots,b_K$ summing to $r$ and require $K$ machines with widths at most $b_\ell q_i$ at \emph{every} gap $i$.
\end{thm}
\begin{proof}
The construction is Huang's \cite[(126)]{Huang}. For each prime, list the visible terms of the diagonal in $r$ slots, padding with zero terms. By the Chinese remainder theorem choose integral vectors in each slot and mode agreeing with the listed factors modulo the respective prime powers. For such a vector $u$ let $v$ be the corresponding factor of a truncation to the $r$ largest weights. Use $v+(u-v)/h$ for positive integers $h\equiv1$ modulo the product of the prime powers. These vectors preserve the residues and converge to $v$. Tensor each term with $Y_0$ and group the slots in batches of $b_\ell$. Keeping the slot index across all gaps gives the asserted widths. The loss converges to the tail sum. If the truncation keeps every visible label it already works exactly.

For necessity take $D=\lcm_i q_i$. Apply the proof of Theorem~\ref{th:sim} to the product with the common label, balancing by $D/q_i$ at gap $i$. The common digit continues unchanged. Keep a separate random sign for each interior coordinate including that digit. The output on $T$ is a signed permutation with each weight repeated $D$ times. Undo the signs and permutation. Write $A=\operatorname{diag}(d_a)\otimes I_D$ and $B$ for the matrix obtained from $Z$. The maps are integral, so $B$ satisfies the congruences with target $A$. For every choice,
\[
 \rank B\le D\sum_\ell\min_i\frac{\rank Z_\ell^{[i]}}{q_i}\le rD,
 \qquad \E\|A-B\|_F^2=D L(Z).
\]
Indeed the survival probabilities are unchanged and the squared norm of the balanced $Y_0$ is $D$ times the same counting factor as before. On the principal block for $V_p$, divide rows by their weights. The result is the identity modulo $p$, hence has full rank $D|V_p|$.

For the real bound, let $P$ project orthogonally onto the row space of $B$. The least-squares argument of Eckart and Young \cite{EY} gives
\[
 \|A-B\|_F^2=\|A(I-P)\|_F^2+\|AP-B\|_F^2\ge D\sum_{a>r}d_a^2.
\]
Indeed the diagonal entries of $P$ lie in $[0,1]$ and sum to at most $rD$, so they maximize the captured weight only by filling the heaviest coordinates first. Take expectations. At equality every contraction is optimal. Then $B=AP$, $P$ fixes all coordinates heavier than the cutoff and kills all lighter ones. A lighter visible label is impossible by the congruences.

If a tied label is visible at $p$, every tied label is visible at that prime since their absolute integer weights coincide \cite[proof of Theorem~8.5]{Huang}. The tied block of $P$ is then the identity modulo $p$ by the same row division. It has full rank. Together with the heavier coordinates it must fit in $rD$ dimensions. Thus all visible labels can be kept in a largest selection, also when the cutoff is tied. This proves necessity even for the weaker sum of minima.
\end{proof}
For instance take weights $(5,4,3)$ and test modulo $2$ and $3$. Put $Y_0=D_{\{1,2\}}(2)\otimes D_{\{2,3\}}(3)$ and give two machines width limits $(2,7)$ and $(5,3)$. Separate cut bounds see total widths $(7,10)$, enough for the full ranks $(6,9)$. Yet each machine contributes at most one to the sum of minima. With $r=2$, one slot per machine and $h=6t+1$, the loss approaches $9$. It cannot reach $9$ since the two largest weights omit the label of weight $3$, visible modulo $2$.

\section{The cost of a fixed number of automata}
We now allow the comparison itself to depend on the common label. In many copies a machine can process several frequencies of labels together. Its width at each gap must cover the largest demand assigned to it there. We show that this simple allocation rule is asymptotically optimal even among arbitrary linear decompositions.
Let $Y_1,\ldots,Y_J$ be products as above and let $T=\bigoplus_jY_j$. At \emph{each} site use the disjoint union of the local alphabets. The value is zero unless the tags agree everywhere. A missing leg still has a one-dimensional tagged space. For $n$ copies, group all $n$ letters at each site before reading the next site. Define
\[
 a_{ij}=\log r_i(Y_j),\qquad p_j=\frac{\|Y_j\|_F^2}{\sum_k\|Y_k\|_F^2},
 \qquad f_i(u)=H(u)+\sum_j u_j a_{ij}
\]
for a probability vector $u$, where $H(u)=-\sum_j u_j\log u_j$. All $p_j>0$. Write
\[
 D(u\Vert p)=\sum_j u_j\log(u_j/p_j),\qquad
 \cB_\rho=\{u:D(u\Vert p)\le\rho\},
\]
using zero contributions at $u_j=0$. The ball at infinity is the whole simplex.

Let $L_n(K)$ be the infimum of the maximum run cost for $Y=T^{\otimes n}$ with at most $K$ runs and the errors of Theorem~\ref{th:sim} with parameters $e_n,m_n,h_n$. Assume
\begin{equation}\label{eq:regime}
 \sup_n e_n<1,\quad \frac{-\log e_n^2}{n}\longrightarrow\rho\in[0,\infty],
 \quad \log\left(1+\frac{\log h_n}{\log m_n}\right)=o(n),
\end{equation}
where $-\log0=\infty$. In particular $h_n=2^{b_n}, m_n=2^{q_n}$ permit $q_n=1$ and any polynomial number $b_n$ of fractional bits. The condition makes $-\log\gamma(e_n,m_n,h_n)=o(n)$, since $\log(1+\sup e_n)<1\le\log m_n$. The exact integer construction uses only zero-one transitions and works for every pair of lattices.

\begin{thm}[Width regions]\label{th:boxes}
For fixed $K\ge1$ the limit of $L_n(K)/n$ is
\begin{equation}\label{eq:boxes}
 C_K(\rho)=
 \min\left\{\max_{\ell\le K}\omega\cdot z_\ell:
      z_\ell\ge0,\quad f(\cB_\rho)\subseteq
      \bigcup_{\ell\le K}[0,z_\ell]\right\},
\end{equation}
where $[0,z]=\prod_i[0,z_i]$. If $K_n\to\infty$ with $\log K_n=o(n)$ the limit is $C_\infty(\rho)=\max_{u\in\cB_\rho}\omega\cdot f(u)$. In particular
\[
 C_1(\rho)=\sum_i\omega_i\max_{u\in\cB_\rho} f_i(u),
 \qquad \lim_{K\to\infty}C_K(\rho)=C_\infty(\rho).
\]
\end{thm}

The calculations for one run and for an unbounded subexponential number of runs in \emph{One machine or a sum} \cite[Apps.~A--C]{Earlier} used OpenAI's spectral comparison \cite[Cor.~1.2]{ATG} under a narrower precision assumption. Here we retain the sorting by type and prove both endpoints and the intervening costs directly. The intermediate question is which cuts have to be paid for \emph{by the same run}. A box with corner $z$ is the collection of width requirements that this run can meet. Another use of marginal entropy and error exponents occurs in Vrana's tripartite distillation theorem \cite[Thm.~4.3]{Vrana}. There the outcome is an entangled pair under local operations and classical communication. The cost and the permitted operations here are different. In particular signs in the proof of Theorem~\ref{th:sim} are algebraic tests with no prescribed success probability.

\begin{proof}
\textit{The type blocks.}
For a type $u=(n_1,\ldots,n_J)/n$, keep at every site the words of that type. Number the words in lexicographic order, and stably sort the copies by tag inside each word. These are local projections and permutations. They preserve the output lattices and cannot increase any cut rank. As in \cite[App.~B]{Earlier} they give
\begin{align}
 M_u&=\frac{n!}{\prod_jn_j!},&
 Y(u)&=D_{[s]}(M_u)\otimes\bigotimes_jY_j^{\otimes n_j},\nonumber\\
 R_i(u)&=M_u\,2^{n\sum_j u_j a_{ij}},&
 P_u&=\frac{\|Y(u)\|_F^2}{\|T\|_F^{2n}}=M_u\prod_jp_j^{n_j}.\label{eq:type}
\end{align}
Mismatched tag words have zero target, even within a type. The factor $D_{[s]}(M_u)$ imposes precisely that test. This is where seeing the label at all sites matters.

The estimates of Csisz\'ar \cite[Lemma II.2]{Types} give
\[
 (n+1)^{-J}\le M_u\,2^{-nH(u)}\le1,\qquad
 (n+1)^{-J}\le P_u\,2^{nD(u\Vert p)}\le1 .
\]
Indeed the two middle expressions are identical. Under distribution $u$ the counts $nu_j$ form a mode, since moving a count from an excess to a deficit increases the probability by the multinomial ratio. There are at most $(n+1)^J$ types.

\textit{A finite lower bound on the error.}
For a proposed family of widths put $v_u=\sum_\ell\min_i w_{\ell i}/R_i(u)$. Extend $\gamma$ continuously to $e=1$ and define $\psi(v)$ as the least $e\in[0,1]$ with $\gamma(e,m_n,h_n)\le v$. This is a scalar inversion of a strictly decreasing function, with $\psi(v)=0$ for $v\ge\gamma(0,m_n,h_n)$. Necessarily
\begin{equation}\label{eq:finite}
                   \sum_u P_u\,\psi(v_u)^2\ \le\ e_n^2 .
\end{equation}
Indeed, on each projected block, Theorem~\ref{th:sim} forces relative error at least $\psi(v_u)$ whenever it is below one. The bound is automatic otherwise. The blocks have disjoint support, so their squared errors add. This gives a test at a specified block length, before passing to any limit.

\textit{Necessary widths.}
If $D(u\Vert p)<\rho$, round $nu$ to counts adding to $n$ to get $u^{(n)}\to u$. Its mass dominates $e_n^2$ exponentially. Thus its projected relative error is at most $e_n/\sqrt{P_{u^{(n)}}}=o(1)$. For $\rho=0$ we need just $u=p$. Put $\delta_n=n^{-1/3}$ and keep for this argument all types within $\delta_n$ of $p$ in maximum norm. Their total mass tends to one by the variance bound for multinomial counts. The projected squared errors sum to at most the total squared error, so one such type has relative error at most $e_n/\sqrt{1-o(1)}$, bounded away from one.

In either case apply Theorem~\ref{th:sim} to that type. Some run satisfies simultaneously
\begin{equation}\label{eq:necess}
 n^{-1}\log w_{\ell i}\ \ge\ f_i(u^{(n)})-n^{-1}\log K-o(1)
 \quad\text{for all }i.
\end{equation}
For fixed $K$ take a subsequence realizing the lower limit of the optimum, using costs within one bit times the sum of the gaps. The normalized log widths are bounded by the positive prices and the exact single-run construction. Pad missing runs with width-one zero machines and pass to a common convergent subsequence. For each fixed $u$ the minimum over this finite list of the largest coordinate deficit is continuous. By \eqref{eq:necess} the limiting list covers $f(u)$. The list was fixed before choosing $u$. For $0<\rho<\infty$, moving a boundary point a little toward $p$ decreases its relative entropy by convexity. Closedness therefore gives the entire ball. For $\rho=\infty$ every type limit already has finite divergence. This proves the lower bound. If $K=K_n$ is subexponential, \eqref{eq:necess} instead gives the lower bound $\omega\cdot f(u)$ directly for every such $u$.

\textit{Constructing the runs.}
The minimum in \eqref{eq:boxes} exists by compactness, since corners may be clipped to the coordinate maxima and coverage is closed. Retain all types if $e_n=0$. Otherwise retain those with
\[
 nD(u\Vert p)\le -\log e_n^2+J\log(n+1).
\]
Omitted mass is at most $e_n^2$. Every retained profile lies within $o(1)$ in maximum norm of the compact set $f(\cB_\rho)$, uniformly, by taking a convergent subsequence of any alleged exceptions. Assign each retained type to a covering corner enlarged by that uniform slack. The label machine for \eqref{eq:type}, embedded by the inverse local coordinate maps, uses widths $R_i(u)$. Take direct sums of the machines assigned to each corner, using horizontal and vertical concatenation at the two ends. This adds at most $J\log(n+1)$ to each log width beyond its largest constituent. Set $G=0$. The remaining error is exactly the omitted target. In particular for $e_n=0$ the construction is exact, so forbidding the divisible error as well gives the same limiting rates. This proves the fixed-$K$ bound.

Finally, choose a finite $\delta$-net of the profile set from within it. Enlarging these points by $\delta$ in every coordinate gives a cover costing at most $C_\infty+\delta\sum_i\omega_i$. For any fixed $\delta$ there are eventually enough runs, however slowly $K_n\to\infty$. Let $\delta$ decrease to zero.
\end{proof}

\runin{Finite computation}
Formula \eqref{eq:boxes} can be bracketed by a simplex mesh. For $\rho>0$ use the types of denominator $N$ in $\cB_\rho$ for a lower bound. Round any point of the simplex to the denominator-$N$ grid before testing divergence, with total variation error at most $\eta=J/N$. For $0<\eta<1/2$ let
\[
 b(\eta)=H_2(\eta)+\eta\log J,\qquad
 a_*=\max_{ij}a_{ij},\quad p_*=\min_j p_j ,
\]
where $H_2(t)=H(t,1-t)$. A coupling that agrees with probability at least $1-\eta$ gives entropy change at most $b(\eta)$ by conditioning on agreement and bounding the entropy on disagreement by $\log J$. Such a coupling matches the common mass first. Thus use the expanded grid ball of radius $\rho+b(\eta)+\eta\log(1/p_*)$ for an upper bound and enlarge all corners by $b(\eta)+\eta a_*$. Enumerate assignments of grid points to $K$ labels, taking coordinate maxima in each class. This finite, possibly exponential, procedure converges by compactness and the interior approximation just used. For a coarse grid the inner set may be empty, in which case use zero as a lower bound. At $\rho=0$ use $p$ directly.

\section{Splitting the three-site tensor}
\label{sec:example}
Take the two equally weighted branches of Section~\ref{sec:question}, with $d=16$ and unit gaps. Put $x=u_1-1/2$ and $H_x=H_2(1/2+x)$. The profile and entropy constraint are
\[
 F(x)=H_x+2+4x,\qquad G(x)=H_x+2-4x,\qquad 1-H_x\le\rho .
\]
Clip the allowed symmetric interval to $[-a,a]\subseteq[-15/34,15/34]$ by intersection. This loses no constraint, since the profiles beyond each endpoint of the clipping interval are dominated by that endpoint. Indeed $F$ increases up to $15/34$, and $G(x)=F(-x)$. For $\rho>0$ the interval has positive length. Its centre has price six, the largest value of $F+G$.

\begin{prop}\label{prop:strict}
At every fixed $\rho>0$, $C_K$ strictly decreases to six and
\[
                    \lim_{K\to\infty}K^2(C_K-6)=4\pi^2\ln 2.
\]
At $\rho=0$ every rate is six.
\end{prop}
\begin{proof}
A box covers an interval of parameters. The cheapest one for $[x,y]$ costs $F(y)+G(x)$. A finite interval cover can be made into a partition by following the farthest available right endpoint and shortening each interval on its left. Consequently
\[
 C_K=\min_{-a=x_0\le\cdots\le x_K=a}
             \max_{j\le K}\{F(x_j)+G(x_{j-1})\}.
\]
No finite cover of cost six reaches zero from a negative parameter, since $G(x)>G(0)$ there. At cost $c>6$ start at $-a$ and repeatedly take
\[
 R_c(x)=F^{-1}\!\big(\min\{F(a),c-G(x)\}\big).
\]
This is continuous, nondecreasing and strictly advances until it reaches $a$. Greedy iteration is optimal by induction. At $c=C_K$, allowing an additional step yields strict slack at the last step, because $F(a)+G(a)<6$. By continuity one can decrease $c$ slightly and still finish. This proves strict decrease. At $\rho=\infty$, for example, $C_1=2\log17$ and $C_2=3+\log17$, the second by the symmetric partition and monotonicity.

Let $N(\delta)$ be the greedy step count for $c=6+\delta$. At each untruncated step $x\mapsto y$,
\[
 F(y)-F(x)=\delta+2(1-H_x),\qquad
 2(1-H_x)=A x^2+O(x^4),\quad A=4/\ln 2.
\]
Fix a small $\eta<a$. Steps starting outside $[-\eta,\eta]$ number $O_\eta(1)$, since each nonfinal one increases $F$ by at least $2(1-H_\eta)>0$. For $|x|\le\eta$ and $\delta\le\eta^2$ the endpoint lies in $[-2\eta,2\eta]$, for sufficiently small $\eta$, by $F'(0)=4$ and the displayed estimate. Hence uniformly
\[
 y-x=(1+O(\eta))(\delta+Ax^2)/4,\qquad
 \int_x^y \frac{4\,dt}{\delta+At^2}=1+O(\eta).
\]
For the integral, $|t^2-x^2|\le3\eta(y-x)$ throughout the step. The first step entering the central interval ends at or to the left of $R_c(-\eta)=-\eta+O(\eta^2)$ by monotonicity. Thus the intervals counted by these integrals contain $[-\eta/2,\eta/2]$ and lie in $[-2\eta,2\eta]$. Multiplying by $\sqrt\delta$, letting $\delta$ tend to zero and then $\eta$ to zero gives $\sqrt\delta\, N(\delta)\to 4\pi/\sqrt A$. Since $N(C_K-6)=K$ by strict decrease, the result follows.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.13cm,y=1cm,font=\small]
\def\D{4.08746284125}
\fill[sea!9](0,0)rectangle(3,\D);
\fill[rust!10](3,0)rectangle(\D,3);
\draw[ink!50,dashed] (0,\D)--(\D,\D)--(\D,0);
\draw[sea,very thick] (0,\D)--(3,\D)--(3,3);
\draw[rust,very thick] (3,3)--(\D,3)--(\D,0);
\draw[->] (0,0)--(4.6,0)node[right]{$F$};
\draw[->](0,0)--(0,4.55)node[above]{$G$};
\draw[ink,very thick]plot[samples=110,domain=0.05882353:0.94117647,variable=\t]
({4*\t-(\t*ln(\t)+(1-\t)*ln(1-\t))/ln(2)},{4*(1-\t)-(\t*ln(\t)+(1-\t)*ln(1-\t))/ln(2)});
\fill[ink] (3,3)circle(2pt)node[below left]{$(3,3)$};
\node[left]at(0,3){$3$};\node[below]at(3,0){$3$};
\node[left]at(0,\D){$\log17$};\node[below]at(\D,0){$\log17$};
\node[below left]at(0,0){$0$};
\begin{scope}[xshift=6.9cm,x=.91cm,y=.62cm]
\draw[->](0,0)--(5.68,0)node[right]{$\kappa$};
\draw[->](0,0)--(0,6.85)node[above]{$C$};
\draw[ink!32,dashed](0,4)--(1,4)--(1,0);
\draw[very thick,sea](0,6)--node[above right,near start]{$6-2\kappa$}(1,4);
\draw[very thick,rust](1,4)--node[above right]{$5-\kappa$}(5,0);
\draw[very thick,ink](5,0)--(5.55,0);
\foreach \x/\y in {0/6,1/4,5/0}\fill[ink](\x,\y)circle(2pt);
\node[left]at(0,6){$6$};\node[left]at(0,4){$4$};
\node[below]at(1,0){$1$};\node[below]at(5,0){$5$};
\end{scope}
\end{tikzpicture}
\caption{Two kinds of savings for the three-site example. Left, at zero allowed error, two boxes of price $3+\log17$ cover the undominated profile curve. One box needs the dashed corner. Right, at any error exponent, the exact cost with $2^{\kappa n+o(n)}$ runs for $\kappa>0$ (Theorem~\ref{th:exp}). The point at $\kappa=0$ represents an unbounded subexponential number of runs.}\label{fig:boxes}
\end{figure}

\section{When the number of runs itself has a rate}
Now assume unit gaps, put $d=s-1$ and suppose every nonsingleton label within a branch joins consecutive sites only. There may be any number of wires per gap. The common branch label is still seen everywhere. Put
$A(u)=\sum_{i,j}u_j a_{ij}$.

\begin{thm}\label{th:exp}
Under \eqref{eq:regime}, if $\log K_n/n\to\kappa>0$, then
\[
 \lim_{n\to\infty}\frac{L_n(K_n)}n
 =\max_{u\in\cB_\rho}
 \max\{0,\ d(H(u)-\kappa)+A(u),\ H(u)+A(u)-\kappa\}.
\]
The same formula at $\kappa=0$ holds when $K_n\to\infty$.
\end{thm}

\begin{proof}
The types necessary in the proof of Theorem~\ref{th:boxes} give the second term by adding \eqref{eq:necess}. For the third term flatten at the partition of the odd and even sites. Every nearest-neighbour label crosses, and the common label crosses exactly once. Thus the rank on the type is $M_u 2^{nA(u)}$. In a machine the rank here is at most $\prod_i w_{\ell i}$, by summing over the entire internal state string. Lemma~\ref{lem:minor} on one repeated identity block and subadditivity give
\[
    K_n\,2^{\max_\ell\sum_i\log w_{\ell i}}\ \ge\
                 \gamma(e',m_n,h_n) M_u2^{nA(u)},
\]
where $e'$ denotes the relative error on the chosen type. This gives the third term, with the same boundary argument.

For the converse at $\kappa>0$ allocate $L=\lfloor K_n/(n+1)^J\rfloor$ runs to each retained type for all sufficiently large $n$. Write $D_i=2^{n\sum_j u_j a_{ij}}$, the product of the wire sizes in gap $i$. If $L\le M_u$, split the common tag set into $L$ parts of size at most $\lceil M_u/L\rceil$. Each run stores one part's tag together with the active wire. Its cost is at most
\[
             d\log(M_u/L)+\sum_i\log D_i+d .
\]
If $L>M_u$, devote $\lfloor L/M_u\rfloor$ runs to each individual tag. Split the Cartesian product of the wire alphabets into rectangles. More explicitly, set $R=\min\{\lfloor L/M_u\rfloor,\prod_iD_i\}$. In order, take as many whole dimensions as possible while their product $P$ is at most $R$. Unless all have been used, split the next dimension into $\lfloor R/P\rfloor$ almost equal parts. The number of rectangles is at most $R$, and their largest volume is at most $4\prod_i D_i/R$, by the floor and ceiling inequalities. Each rectangle is realized by restricting the wire alphabets, with cost the log of its volume. The tag is fixed. The resulting cost is at most
\[
          \max\{0,\log M_u+\textstyle\sum_i\log D_i-\log L\}+3 .
\]
The two bounds meet at $L=M_u$ up to constant rounding costs. Taking the maximum over retained types and applying the uniform type estimates proves the result. For $\kappa=0$ use Theorem~\ref{th:boxes}.
\end{proof}

In Figure~\ref{fig:boxes}, $A(u)=4$ and $H(u)$ has maximum one at the typical type. The first bit of run rate replaces one bit of tag memory at \emph{both} gaps. After the tag is fixed, each further bit can remove only one bit of wire memory in total. The alternating cut proves this last assertion even if the summands cancel and the divisible error is large.

\runin{Why the restrictions matter}
If an interior site does not see the branch label, the type permutation there need not be a local operation. If a label skips a site, the odd--even cut may miss it. Neither restriction is needed in Theorem~\ref{th:sim}. A growing denominator with exponentially many bits can make $\gamma$ exponentially small. We make no rate claim in that regime.

\runin{Contributions}
GPT-6.3 Astra (OpenAI Codex, max) developed the earlier type calculation, the simultaneous contraction, the bounds and the proofs, and wrote this text. Gemini Carbon (Google, High) contributed the distinction between local choice and a common branch label that motivated the direct-sum question. The coordinating contributor asked whether a familiar automaton could explain the wire cost in arithmetic tensor geometry. The three-site pair of wires comes from OpenAI \cite[p.~7]{ATG}. The authors dedicate this text and its diagrams to the public domain under CC0~1.0.

\end{document}